\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\numberwithin{equation}{section}

\title{Three-piece dissections of regular polygons into rectangles}
\author{Liam Moore}
\address{Unaffiliated}
\email{lem0510@icloud.com}

\begin{document}

\begin{abstract}
We prove that a regular decagon cannot be cut into three polygonal pieces that rearrange into a rectangle. So the least number of pieces is $r(10)=4$, matching a four-piece dissection of Theobald. More generally, for $n=6k-8$ we determine the structure that any $k$-piece dissection of a regular $n$-gon into a convex polygon lacking its interior angle would need, and deduce that no such dissection forms a rectangle or a regular polygon. We also prove that a regular $9$-gon has no three-piece dissection into a rectangle, so $r(9)\ge4$. Finally, we show that, for $n\ge5$, angle balance excludes a three-piece dissection of a regular $n$-gon into a rectangle exactly when $n\ge9$. The proofs use angle balance, in the form developed in earlier work of the author; related angle counts were used by Kish and others. Pieces are simple polygons and may be turned over.
\end{abstract}

\maketitle

\section{Introduction}

Let $r(n)$ be the least number of pieces in a dissection of a regular $n$-gon into a rectangle of any proportions. Sloane and Theobald \cite{ST} give upper bounds for $n\le16$, including $r(10)\le4$ from a four-piece dissection of Theobald \cite{Theobald}. The author proved in \cite{M} that two pieces never suffice for $n\ge5$ (see also Kish \cite{Kish} and, for more general pieces, Kiss, L\'angi and Pej\'o \cite{KLP} and Pej\'o \cite{Pejo}), and in \cite{P1} that $r(n)\ge\lceil(n+2)/4\rceil$. The slightly weaker bound $r(n)\ge n/4$ already follows from the argument that Kranakis, Krizanc and Urrutia \cite{KKU} gave for squares. Apart from the result below, the only exact values we know of are $r(3)=2$, $r(4)=1$ and $r(6)=3$ \cite{OEIS,ST,M}; for $r(10)$ the earlier bounds leave $3$ or $4$.

Throughout, angles are in degrees, pieces are simple polygons and may be turned over, $\alpha=180-360/n$ is the interior angle of a regular $n$-gon, and $\beta=360/n$.

\begin{mainthm}\label{thm:A}
A regular decagon has no three-piece dissection into a rectangle. Hence $r(10)=4$. More generally, for $k\ge3$ and $n=6k-8$, a regular $n$-gon has no $k$-piece dissection into a rectangle, into a regular polygon with a different number of sides, or into any convex polygon lacking angle $\alpha$ with fewer than $2k-2$ vertices.
\end{mainthm}

\begin{mainthm}\label{thm:B}
A regular $9$-gon has no three-piece dissection into a rectangle. Hence $r(9)\ge4$.
\end{mainthm}

\begin{mainthm}\label{thm:C}
For $n\ge5$, angle balance excludes a three-piece dissection of a regular $n$-gon into a rectangle if and only if $n\ge9$.
\end{mainthm}

So angle balance alone cannot decide whether $r(5)$, $r(7)$ or $r(8)$ equals $3$; for $k=4$, the same holds for $r(12)$ (Proposition~\ref{prop:twelve}). As a by-product, the regular-polygon bound of \cite{P1} improves to $\lceil(N+9)/6\rceil$ (Corollary~\ref{cor:pairsbound}).

\subsection*{Related work} An earlier version of this paper was made available from the author's website on December 14, 2026. The results were found independently of two related manuscripts. Pej\'o \cite[Theorem~1]{Pejo} (December 18, 2026) proves $k\ge\max\{3,\lceil(n+8)/6\rceil\}$ for a regular $n$-gon, $n\ge5$, and any convex target without angle $\alpha$, for pieces that may be bounded by curves; for $n=9$ and $n=10$ this bound is $3$. The manuscript \cite{RPD}, first posted on December 13, 2026, states a bound for dissections between regular polygons that is at least as strong as Corollary~\ref{cor:pairsbound}, and that no two noncongruent regular polygons have a dissection into at most three connected pieces. It does not treat rectangles that are not squares.

To our knowledge, the following have not appeared elsewhere: the value $r(10)=4$ and the bound $r(9)\ge4$, for rectangles of any proportions; the description of the equality case $n=6k-8$ for convex targets without angle $\alpha$; and Theorem~\ref{thm:C}, which determines when angle balance excludes three pieces. The earlier bounds cited above give only $r(9)\ge3$ and $r(10)\ge3$. For squares, the exclusion of three pieces is already stated in \cite{RPD}. For $k\ge4$, the rectangle case of Theorem~\ref{thm:A} already follows from the bound $r(n)\ge\lceil(n+2)/4\rceil$ of \cite{P1}. The upper bound $r(10)\le4$ is Theobald's.
\section{Preliminaries}\label{sec:prelim}

We use the framework of the author's paper \cite{P1}, summarized here.

\begin{itemize}
\item \emph{Tilings and meeting points.} Each tiling of a convex polygon $X$ by $k$ pieces has \emph{meeting points}: interior points in $s\ge3$ pieces, of weight $s-2$, and boundary points in $s\ge2$ pieces, of weight $s-1$. The weights add up to $2(k-1)$, and at least two meeting points lie on $\partial X$ \cite[Lemmas~2.3 and~2.4]{P1}.
\item \emph{Records.} The \emph{record} of a meeting point lists, for each piece there, $+1$ at its angle if convex, and $-1$ at $360-\psi$ if its angle $\psi$ is reflex. Interior meeting points have type (i) (all angles below $180$, positive entries adding up to $360$), type (ii) (one angle $180$, the others adding up to $180$), or type (iii) (one reflex angle $\psi$; positive entries adding up to $\sigma=360-\psi$, and $-1$ at $\sigma$). Boundary records have positive entries adding up to the angle of $X$ there \cite[Lemma~3.2]{P1}.
\item \emph{Angle balance.} The angle balance $\mu$ is the sum of all records plus one entry for each vertex of $X$ that is not a meeting point. In a dissection of $P$ into $Q$, the balances computed in $P$ and in $Q$ are equal \cite[Theorem~3.3]{P1}. All arguments below use only \emph{angle data} \cite[Definition~3.5]{P1}, that is, declared meeting points with angles satisfying the rules above.
\item \emph{Totals.} Let $B$, $I$ count boundary and interior meeting points, $B_s$ the boundary ones that are not vertices, $I_c,I_s,I_r$ those of types (i), (ii), (iii), and $V$ those at vertices. With $\Xi=B_s+2I_c+I_s$, a polygon with $m$ vertices has $\sum\mu=m+2(k-1)+\Xi$, and a $k$-piece dissection of a convex $n$-gon $P$ into a convex $m$-gon $Q$ satisfies $n-m=\Xi_Q-\Xi_P$ \cite[Lemma~3.6, Theorem~4.4]{P1}.
\item \emph{Counting an angle.} For $90<\gamma<180$ \cite[Lemma~4.1]{P1}: a boundary record contains $\gamma$ at most once, and not at all at a vertex of angle at most $\gamma$. If $3\gamma>360$, an interior record contains $\gamma$ with multiplicity between $-1$ and $2$. Multiplicity $2$ occurs only in type (i), and then the other entries add up to $360-2\gamma$; types (ii) and (iii) have at most $1$; and $-1$ occurs only in type (iii) with $\sigma=\gamma$.
\end{itemize}

\section{Three pieces}\label{sec:three}

\begin{lemma}\label{lem:three}
Consider a tiling or angle data with $k=3$.
\begin{enumerate}[label=(\alph*)]
\item There are at most four meeting points, and each interior one has $s=3$ and weight $1$.
\item $\Xi\le6-2I_r$. Equality holds exactly when all weights are $1$, $B=B_s=2$, and $I_s=0$.
\item If $\Xi\ge5$, then all weights are $1$ and $I_r=0$. Either $\Xi=6$ with $(B_s,I_c)=(2,2)$ and $V=0$; or $\Xi=5$ and $(B_s,I_c,I_s,V)\in\{(2,1,1,0),(3,1,0,0),(1,2,0,1)\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The weights add up to $4$, and $s\le3$. (b) $\Xi\le B_s+2(I-I_r)\le2(B+I)-B-2I_r\le6-2I_r$. (c) If some weight exceeds $1$, then $B+I\le3$ and $\Xi\le4$. So $B+I=4$ and $I_r=0$ by (b). Then $I_c=\Xi-4+V$, and $B_s+V\ge2$, $I_c+I_s\le2$ leave only the listed cases.
\end{proof}

\begin{lemma}\label{lem:gamma3}
For $k=3$, the facts on counting an angle hold for all $\gamma\ne120$ with $90<\gamma<180$. A type (iii) record contains $\gamma$ with multiplicity $1$ only if it is $\gamma,\sigma-\gamma,-\sigma$ with $\sigma>\gamma$.
\end{lemma}

\begin{proof}
A type (i) point has exactly three angles, and $3\gamma\ne360$.
\end{proof}

\section{The equality case and the decagon}\label{sec:equality}

\begin{theorem}\label{thm:equality}
Let $k\ge3$, $n=6k-8$, and let $Q$ be convex without angle $\alpha$. If a regular $n$-gon has a $k$-piece dissection into $Q$, then:
\begin{enumerate}[label=(\alph*)]
\item exactly two points of $\partial Q$ lie in two pieces, at angles $\tau_1,\tau_2>\alpha$ of $Q$ (with $\tau=180$ on sides);
\item exactly $2k-2$ vertices of $Q$ lie in one piece;
\item their angles, together with $\tau_1-\alpha$, $\tau_2-\alpha$ and $2k-4$ copies of $2\beta$, split into $2k-2$ pairs with sum $\alpha$.
\end{enumerate}
\end{theorem}

\begin{proof}
Here $\alpha>120$. By the facts on counting an angle, in $P$ we have $\mu(\alpha)\ge n-B-I\ge n-2(k-1)=4k-6$, and in $Q$ we have $\mu(\alpha)\le B+2I\le4k-6$. So all these inequalities are equalities. Hence:
\begin{itemize}
\item every meeting point of $P$ has weight $1$, and is either a vertex with record $u,\alpha-u$ or of type (iii) with record $b,\alpha-b,-\alpha$;
\item $Q$ has exactly two boundary meeting points, with records $\alpha,\tau-\alpha$, and $2k-4$ interior ones, with records $\alpha,\alpha,2\beta$.
\end{itemize}
Away from $\alpha$, the balance in $P$ is the list of these $2k-2$ pairs. In $Q$ it is the list in (c), all of whose entries differ from $\alpha$, since $\tau-\alpha\le\beta$ and $2\beta\ne\alpha$. So the two lists are equal.
\end{proof}

\begin{corollary}\label{cor:equality}
Let $k\ge3$ and $n=6k-8$. A regular $n$-gon has no $k$-piece dissection into (a) a convex polygon without angle $\alpha$ having fewer than $2k-2$ vertices, (b) a rectangle, or (c) a regular $m$-gon with $m\ne n$.
\end{corollary}

\begin{proof}
(a) is Theorem~\ref{thm:equality}(b).

(b) For $k\ge4$ use (a). For $k=3$, the list in Theorem~\ref{thm:equality}(c) is $90^{\times4},36^{\times2},72^{\times2}$, and $90$ has no partner $54$.

(c) If $m>n$, then at least $m-2>2k-2$ vertices lie in one piece. If $m<n$, then the angle $q=180-360/m$ of $Q$ is less than $\alpha$. So the two boundary meeting points lie on sides, which forces $m=2k-2$ and $n=3m-2$. A partner $\alpha-q$ of $q$ would need to equal $\beta$, $2\beta$ or $q$. That means $n=2m$, $n=3m$ or $4/m-2/n=1$, all impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Corollary~\ref{cor:equality} with $k=3$ excludes three pieces for the decagon. Theobald's dissection \cite{Theobald,ST} uses four. The general statement is Corollary~\ref{cor:equality}.
\end{proof}

\begin{corollary}\label{cor:pairsbound}
A dissection of a regular $n$-gon into a regular $m$-gon, with $n\ne m$ and $N=\max(n,m)\ge5$, has at least $\lceil(N+9)/6\rceil$ pieces.
\end{corollary}

\begin{proof}
By \cite[Corollary~4.7]{P1}, $k\ge(N+8)/6$. Since $N\ge5$, this gives $k\ge3$. The case $k=(N+8)/6$, that is $N=6k-8$, is excluded by Corollary~\ref{cor:equality}(c).
\end{proof}

\section{The \texorpdfstring{$9$}{9}-gon}\label{sec:nine}

\begin{theorem}\label{thm:nine}
A regular $9$-gon has no three-piece dissection into a rectangle.
\end{theorem}

\begin{proof}
Here $\alpha=140$. By the totals and Lemma~\ref{lem:three}(b), $\Xi_Q=\Xi_P+5\in\{5,6\}$. So $P$ has no type (i) points, and $\Xi_P$ equals the number $Y$ of its side and type (ii) points.

By Lemma~\ref{lem:three}(c), $Q$ is one of the four configurations listed there, and by Lemma~\ref{lem:gamma3}, $\mu(140)\le\Xi_Q$. In $P$, Lemma~\ref{lem:gamma3} gives $\mu(140)\ge9-(4-Y)=5+\Xi_P=\Xi_Q$. Equality throughout means that $P$ has four weight-$1$ points: the $Y$ points without entry $140$, and pairs $u,140-u$ (vertex records or type (iii) records with $\sigma=140$). Every point of $Q$ is at its maximum.

Away from $140$, $P$ therefore gives $4-\Xi_P$ pairs adding up to $140$, plus one pair adding up to $180$ if $\Xi_P=1$. Depending on the configuration, $Q$ gives:
\begin{itemize}
\item $\Xi_Q=6$: $90^{\times4},40^{\times2},80^{\times2}$;
\item $(2,1,1,0)$ or $(3,1,0,0)$: $90^{\times4},40^{\times3},80$;
\item $(1,2,0,1)$: $90^{\times3},40,80^{\times2},y,90-y$.
\end{itemize}
In the first list no two entries add up to $140$. In the others each $90$ needs a partner $50$, and at most one of $y,90-y$ is $50$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Combine Theorem~\ref{thm:nine} with \cite[Corollary~2.10]{M}.
\end{proof}

\section{The reach of angle balance}\label{sec:reach}

\begin{proposition}\label{prop:rectdata}
For $5\le n\le8$, the following angle data for a regular $n$-gon and a square, with $k=3$, have equal balances. V, S, I denote vertex, side and interior records.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{c|l|l}
$n$ & regular $n$-gon & square\\\hline
$5$ & V: $72,36$ twice; S: $90,90$ twice & S: $72,108$ three times; I: $36,36,288$\\
$6$ & V: $90,30$ twice; $60,60$; I: $90,90,180$ & S: $30,120,30$; $60,120$ twice\\
$7$ & V: $\frac{720}7,\frac{180}7$ twice; $\frac{450}7,\frac{450}7$; S: $90,90$ & V: $\frac{180}7,\frac{450}7$ twice; I: $\frac{900}7,\frac{900}7,\frac{720}7$ twice\\
$8$ & V: $90,45$ twice; I: $90,90,180$ twice & S: $135,45$ twice; I: $135,135,90$ twice
\end{tabular}
\end{center}
\end{proposition}

\begin{proof}
In each line, the angles at each point add up correctly, the weights add up to $4$, and at least two points lie on the boundary. The balances are:
\begin{itemize}
\item $n=5$: $108^{\times3},90^{\times4},72^{\times2},36^{\times2}$;
\item $n=6$: $120^{\times3},90^{\times4},60^{\times2},30^{\times2}$;
\item $n=7$: $(\frac{900}7)^{\times4},(\frac{720}7)^{\times2},(\frac{450}7)^{\times2},90^{\times2},(\frac{180}7)^{\times2}$;
\item $n=8$: $135^{\times6},90^{\times6},45^{\times2}$.
\end{itemize}
The line $n=6$ records the three-piece dissection of Sloane and Theobald \cite{ST}, which the author wrote out in coordinates in \cite[Corollary~2.10]{M}.
\end{proof}

\begin{theorem}\label{thm:reach}
For $n\ge5$, there are angle data for a regular $n$-gon and a rectangle with $k=3$ and equal balances if and only if $n\le8$.
\end{theorem}

\begin{proof}
For $n\ge11$, use \cite[Corollary~4.3]{P1}. For $n=10$, use Corollary~\ref{cor:equality}(b), and for $n=9$, Theorem~\ref{thm:nine}. All of these use only angle data. Rectangles and squares have the same angles, so Proposition~\ref{prop:rectdata} covers $n\le8$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
This is Theorem~\ref{thm:reach}.
\end{proof}

\begin{proposition}\label{prop:twelve}
For a regular $12$-gon and a rectangle with $k=4$, the following angle data have equal balances $150^{\times10},90^{\times4},60^{\times4},30^{\times2}$.
\begin{itemize}
\item In the $12$-gon: vertex records $90,60$; $90,60$; $120,30$; interior records $60,60,240$; $90,90,180$; $30,150,180$.
\item In the rectangle: side records $150,30$ twice, and interior records $150,150,60$ four times.
\end{itemize}
So angle balance alone cannot decide whether $r(12)=4$.
\end{proposition}

\section{Open problems}

\begin{enumerate}[label=(\arabic*)]
\item Determine $r(5)$, $r(7)$ and $r(8)$. By Theorem~\ref{thm:C}, proving that any of them is greater than $3$ requires information beyond angle balance.
\item Is $r(9)=4$? Is $r(12)=4$?
\item Extend these results to curved or disconnected pieces.
\end{enumerate}

\section*{Acknowledgements}
The author used Claude Opus 5.6 (Anthropic) to help explore arguments and prepare this manuscript, to check the proofs, to search the literature, and to draft corrections and the comparison with related work. The author takes full responsibility for the contents.

\end{document}